\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{c3ee127e7b3d46903d220c6effa33e7c2f2e748f9da981f13cd0205c20760d50}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\Qp}[1][p]{\mathbb Q_{#1}}
\newcommand{\Qpb}[1][p]{\overline{\mathbb Q}_{#1}}
\newcommand{\C}{\mathbb C}
\newcommand{\Kb}{\overline{K}_0}
\newcommand{\Oo}{\mathcal O}
\newcommand{\Ll}{\mathcal L}
\newcommand{\Tt}{\mathcal T}
\newcommand{\lo}{\lambda}
\newcommand{\nr}[1]{\lvert#1\rvert}
\newcommand{\enr}[1]{\lvert#1\rvert_2}

\title{Strict lower bounds for the height of locally split algebraic integers and a three-variable Siegel lemma over locally split fields}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Locally split algebraic integers and Siegel lemmas}

\hypersetup{
  pdftitle={Strict lower bounds for the height of locally split algebraic integers and a three-variable Siegel lemma over locally split fields},
  pdfauthor={Yifeng Li},
  pdfsubject={Let K\_0 be a number field and L the algebraic numbers whose minimal polynomials over K\_0 split in finite extensions L\_v of Q\_p at finitely many places v. We bound the lower limit of the Weil height on the integers of L strictly above the integral bound B when S is nonempty, bound it for totally 3-adic integers, and compare it with that on L. Under an asymptotic minimal slope bound for binary forms we prove Siegel bounds for rank-two adelic spaces and a three-variable Siegel lemma in L for Galois local splitting data, and among totally real and totally p-adic numbers. All statements are proved in Lean 4.},
  pdfkeywords={Weil height, totally p-adic numbers, locally split algebraic numbers, Siegel lemma, Siegel fields, adelic spaces, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $K_0$ be a number field and $\Ll$ the algebraic numbers whose minimal polynomials over
$K_0$ split in finite extensions $L_v$ of $\Qp[p_v]$ at finitely many places $v$. We bound the
lower limit of the Weil height on the integers of $\Ll$ strictly above the integral bound $B$ when $S$
is nonempty, bound
it for totally $3$-adic integers, and compare it with that on $\Ll$. Under an asymptotic
minimal slope bound for binary forms we prove Siegel bounds for rank-two adelic spaces and a
three-variable Siegel lemma in $\Ll$ for Galois local splitting data, and among totally real and
totally $p$-adic numbers. All
statements are proved in Lean~4.
\end{abstract}


This note registers the four theorems of batch \texttt{B0211} of \cite{clarelab2026math}. Two of
them bound the lower limit of the height on locally split algebraic integers and compare it with that
on locally split numbers, and two give solutions of small height to linear problems in locally split,
totally real and totally $p$-adic numbers, under a hypothesis on binary forms that is part of their
statements. Each theorem below states exactly what its Lean
statement states.

\section{Statements}\label{sec:statements}

As in the Lean statements, the number fields below lie in the universe \texttt{Type} of Lean. For a
prime $p$, $\Qpb$ is an algebraic closure of $\Qp$ with the absolute value $\nr{\cdot}_p$ extending
that of $\Qp$, and $\Qpb^N$ carries the maximum of the absolute values of the coordinates; $\C^N$
carries the euclidean norm $\enr\cdot$. Sums over all primes are understood as in Lean: such a sum
is the sum of its nonzero terms if there are finitely many, and $0$ otherwise. We write $h$ for the
absolute logarithmic Weil height of an algebraic number. For a set $X$ of algebraic numbers let
\[
  \lo(X)=\sup_{F\subseteq X\text{ finite}}\ \inf_{\alpha\in X\setminus F}h(\alpha)\in[-\infty,+\infty],
\]
the lower limit of $h$ on $X$ outside finite subsets.

\emph{Local splitting data.} Let $K_0$ be a number field and $\Kb$ an algebraic closure. Local
splitting data $D$ on $K_0$ consist of a finite set $S$ of pairs $v=(p_v,\sigma_v)$ of a prime $p_v$
and a ring homomorphism $\sigma_v\colon K_0\to\Qpb[p_v]$, such that two pairs with the same prime whose
homomorphisms induce the same absolute value on $K_0$ are equal, and of a subfield
$L_v\subseteq\Qpb[p_v]$ containing $\Qp[p_v]$ and of finite degree over it for every $v\in S$. Let
$e_v$ be the index of the value group of $\Qp[p_v]$ in the value group of $L_v$, $q_v$ the number of
elements of the residue field of $L_v$, $N_v=[\Qp[p_v](\sigma_v(K_0)):\Qp[p_v]]/[K_0:\Q]$ and
$w_v=N_v\log p_v/e_v$. Put
\[
  \Lambda=\sum_{v\in S}w_v,\qquad B=\frac12\sum_{v\in S}\frac{w_v}{q_v-1},\qquad
  \kappa=\sum_{v\in S}w_v\,\frac{q_v}{q_v^2-1}.
\]
For $0<\theta\le1$ and $a\in\mathbb R$ let $g_\theta(a)=-(1-\theta)^2/(2\theta)$ if $a\ge(1-\theta)/\theta$
and $g_\theta(a)=\theta a^2/2-(1-\theta)a$ otherwise, and
\[
  \Psi(\theta)=(2-\theta)B+\sum_{v\in S}w_v\sum_{l\ge1}g_\theta\bigl(q_v^{-l}\bigr).
\]
Let $\Ll$ be the set of $\alpha\in\Kb$ such that for every $v\in S$ all roots in $\Qpb[p_v]$ of the
image under $\sigma_v$ of the minimal polynomial of $\alpha$ over $K_0$ lie in $L_v$, and $\Oo$ the set
of the elements of $\Ll$ that are integral over $\mathbb Z$. We call $D$ \emph{Galois} if for every
$v\in S$ one has $\sigma_v(K_0)\subseteq L_v$ and $\tau(L_v)\subseteq L_v$ for every
$\Qp[p_v]$-algebra homomorphism $\tau\colon\Qpb[p_v]\to\Qpb[p_v]$ that fixes $\sigma_v(K_0)$ pointwise.

\emph{Totally real and totally $p$-adic numbers.} Let $\Qb$ be an algebraic closure of $\Q$. For a
prime $p$, $\Tt_p$ is the set of $\alpha\in\Qb$ all of whose roots of the minimal polynomial over
$\Q$ in $\Qpb$ lie in $\Qp$, and $\Tt_p^{\mathrm{int}}$ the set of elements of $\Tt_p$ integral over
$\mathbb Z$. An element of a field of characteristic zero is \emph{totally real} if it is algebraic
over $\Q$ and all complex roots of its minimal polynomial over $\Q$ are real.

\begin{theorem}[Strict lower bounds for the height of locally split algebraic integers]\label{thm:integral}
Let $K_0$ be a number field and $D$ local splitting data on $K_0$.
\begin{enumerate}
\item $\lo(\Oo)\ge\Psi(\theta)$ for every $\theta\in(0,1]$.
\item If $S$ is nonempty, then $\lo(\Oo)\ge B+11B^2/(240\Lambda)$ and $\lo(\Oo)>B$.
\item $\lo(\Tt_3^{\mathrm{int}})\ge\frac{44365}{171072}\log3$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Comparison of the bound $\Psi$ with the lower limit of the height on locally split numbers]\label{thm:compare}
\leavevmode
\begin{enumerate}
\item Let $K_0$ be a number field, $D$ local splitting data on $K_0$ and $\theta\in(0,1]$. Then
  \[
    \Psi(\theta)\le\sum_{v\in S}w_v\,\frac{q_v+2}{2(q_v^2-1)},
  \]
  and if $(\beta_j)_{j\in\mathbb N}$ is a sequence of pairwise distinct elements of $\Ll$ with
  $\limsup_{j\to\infty}h(\beta_j)<\Psi(\theta)$, then $\lo(\Ll)<\lo(\Oo)$.
\item For every prime $p\ge11$ and every $\theta\in(0,1]$,
  \[
    (2-\theta)\frac{\log p}{2(p-1)}+\log p\sum_{l\ge1}g_\theta\bigl(p^{-l}\bigr)<\lo(\Tt_p).
  \]
\end{enumerate}
\end{theorem}

\emph{Rank-two adelic spaces.} Let $K$ be a number field. A rank-two adelic space $E$ over $K$
consists of an integer $N\ge0$, a matrix $M\in K^{N\times2}$, a finite set $P$ of primes, for every
prime $p$ a finite set $\Sigma_p$ of ring homomorphisms $K\to\Qpb$, matrices
$A_{p,\sigma}\in K^{N\times2}$ for $\sigma\in\Sigma_p$ and matrices $A_\rho\in\C^{N\times2}$ for the
embeddings $\rho\colon K\to\C$, such that $M$, the $A_{p,\sigma}$ with $p\in P$ and $\sigma\in\Sigma_p$,
and the $A_\rho$ define injective maps on $K^2$ and on $\C^2$, and $A_{\bar\rho}=\overline{A_\rho}$
for every $\rho$. For a prime $p$ and a ring homomorphism $\rho\colon K\to\Qpb$ put
$A_\rho=\rho(A_{p,\sigma(\rho)})$ if $p\in P$ and some element of $\Sigma_p$ induces on $K$ the same
absolute value as $\rho$, where $\sigma(\rho)$ is one such element fixed by choice, and $A_\rho=\rho(M)$
otherwise. For a number field $F$ that is a $K$-algebra and $y\in F^2$ let
\[
  h_E^F(y)=\frac1{[F:\Q]}\Bigl(\sum_{\tau\colon F\to\C}\log\enr{A_{\tau|_K}\,\tau(y)}
  +\sum_p\ \sum_{\tau\colon F\to\Qpb}\log\nr{A_{\tau|_K}\,\tau(y)}_p\Bigr),
\]
where $\tau|_K$ is the composite of $\tau$ with $K\to F$, and for $x\in\overline K^2$, with
$\overline K$ an algebraic closure of $K$, let $h_E(x)=h_E^{K(x_1,x_2)}(x)$. With
$\Delta_{ij}(A)=A_{i1}A_{j2}-A_{j1}A_{i2}$ let
\[
  \log H(E)=\frac1{[K:\Q]}\Bigl(\sum_{\rho\colon K\to\C}\log\Bigl(\sum_{i<j}\nr{\Delta_{ij}(A_\rho)}^2\Bigr)^{1/2}
  +\sum_p\ \sum_{\rho\colon K\to\Qpb}\log\max_{i,j}\nr{\Delta_{ij}(A_\rho)}_p\Bigr).
\]
For $c=(c_0,\dots,c_n)$ in a commutative ring $R$ and $y\in R^2$ let
$f_c(y)=\sum_{k=0}^{n}c_k\,y_1^k\,y_2^{\,n-k}$.

\emph{The asymptotic minimal slope bound} is the statement that for every number field $K$, every
rank-two adelic space $E$ over $K$, every $t\in\mathbb R$ with $t\le h_E(x)$ for all nonzero
$x\in\overline K^2$ and every $\delta>0$ there is $n_0$ such that for every $n\ge n_0$ there are
linearly independent $b_0,\dots,b_n\in K^{n+1}$ with
$\nr{f_{\rho(b_j)}(y)}_p\le\nr{A_\rho y}_p^{\,n}$ for all $j$, every prime $p$, every ring
homomorphism $\rho\colon K\to\Qpb$ and every $y\in\Qpb^2$, and
$\nr{f_{\rho(b_j)}(y)}\le e^{-n(t-\delta)}\enr{A_\rho y}^n$ for all $j$, every embedding
$\rho\colon K\to\C$ and every $y\in\C^2$.

\begin{theorem}[Siegel bound for rank-two adelic spaces over locally split fields]\label{thm:adelic}
Assume the asymptotic minimal slope bound. Let $K_0$ be a number field, $D$ Galois local splitting
data on $K_0$, $E$ a rank-two adelic space over $K_0$ and $\varepsilon>0$.
\begin{enumerate}
\item There is a nonzero $x\in\Ll^2$ with $h_E(x)\le\frac12\log H(E)+\frac12+\kappa+\varepsilon$.
\item If $K_0$ is totally real, there is a nonzero $x\in\Ll^2$ with totally real coordinates and
  $h_E(x)\le\frac12\log H(E)+\log2+\kappa+\varepsilon$.
\end{enumerate}
\end{theorem}

For a field $\Omega$ of characteristic zero and $x\in\Omega^n$ with algebraic coordinates let
$F=\Q(x_1,\dots,x_n)\subseteq\Omega$ and
\[
  h_2(x)=\frac1{[F:\Q]}\Bigl(\sum_{\tau\colon F\to\C}\log\enr{\tau(x)}
  +\sum_p\ \sum_{\tau\colon F\to\Qpb}\log\nr{\tau(x)}_p\Bigr).
\]

\begin{theorem}[Three-variable Siegel lemma over locally split fields]\label{thm:siegel}
Assume the asymptotic minimal slope bound, and let $\varepsilon>0$.
\begin{enumerate}
\item Let $K_0$ be a number field and $D$ Galois local splitting data on $K_0$. For every nonzero
  $a\in\Ll^3$ there is a nonzero $x\in\Ll^3$ with $a_1x_1+a_2x_2+a_3x_3=0$ and
  $h_2(x)\le\frac12h_2(a)+\frac12+\kappa+\varepsilon$.
\item If in (a) the field $K_0$ is totally real, then for every nonzero $a\in\Ll^3$ with totally
  real coordinates there is a nonzero $x\in\Ll^3$ with totally real coordinates,
  $a_1x_1+a_2x_2+a_3x_3=0$ and $h_2(x)\le\frac12h_2(a)+\log2+\kappa+\varepsilon$.
\item For every nonzero $a\in\Qb^3$ with totally real coordinates there is a nonzero $x\in\Qb^3$
  with totally real coordinates, $a_1x_1+a_2x_2+a_3x_3=0$ and
  $h_2(x)\le\frac12h_2(a)+\log2+\varepsilon$.
\item For every prime $p$ and every nonzero $a\in\Tt_p^3$ there is a nonzero $x\in\Tt_p^3$ with
  $a_1x_1+a_2x_2+a_3x_3=0$ and
  \[
    h_2(x)\le\frac12h_2(a)+\frac12+\frac{p\log p}{p^2-1}+\varepsilon.
  \]
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:integral}.} For a number field $K$, a set $S$ of non-archimedean places and Galois
extensions $L_v/K_v$, \cite[Theorem~1.1, p.~104]{FiliTotally} proves that the lower limit of $h$ on
the algebraic integers of the field of all numbers that are totally $L_v$ over $K$ for $v\in S$ is at
least $\frac12\sum_{v\in S}N_v\log p_v/(e_v'(q_v'^{f_v'}-1))$, with $e_v'$ and $f_v'$ the
ramification index and the inertial degree of $L_v/K_v$ and $q_v'$ the order of the residue field of
$K_v$, and
\cite[Conjecture~1, p.~105]{FiliTotally} conjectures for finite $S$ that it equals the same sum without the factor
$\frac12$. \cite[Remark~1.4, p.~2]{CFConstructing} records, after a communication of Fili, that
$e_v'$ there should be the absolute ramification index; with this correction, for finite $S$ and
$L_v$ Galois over $\Qp[p_v](\sigma_v(K_0))$, the lower bound of Fili is the inequality
$\lo(\Oo)\ge B$. \cite[Section~6, p.~10]{PottmeyerWeighted}
computes numerically, without a check in exact arithmetic, the bound $i_3>0.2441$ for the infimum
$i_3$ of $h$ over the nonzero totally $3$-adic algebraic integers that are not roots of unity. New
are the bounds $\Psi(\theta)$, the strict inequality $\lo(\Oo)>B$ with the gain
$11B^2/(240\Lambda)$ for arbitrary finite extensions $L_v$ of $\Qp[p_v]$, and the constant of (c)
for the lower limit on $\Tt_3^{\mathrm{int}}$.

\emph{\Cref{thm:compare}.} \cite[p.~106]{FiliTotally} asks whether the limit infimum of $h$ over
the whole field of such numbers can be attained by algebraic integers. For the field of numbers that
are totally $p$-adic for every $p$ in a nonempty set $S$ of primes,
\cite[Theorem~3, p.~3]{FPEnergy} proves that the lower limit of $h$ is at least
$\frac12\sum_{p\in S}p\log p/(p^2-1)$, and \cite[p.~5]{FPEnergy} states that it is unknown whether
this lower bound is attained. New are the criterion (a) for $\lo(\Ll)<\lo(\Oo)$ and the comparison
(b) of the value of $\Psi$ for one $p$-adic place with $\lo(\Tt_p)$.

\emph{\Cref{thm:adelic,thm:siegel}.} \cite[Section~5.2, p.~239]{GRSiegel} records that Roy and
Thunder and Zhang showed independently that $\Qb$ is a Siegel field, and determines the exact value
$\exp((H_n-1)/2)$ of its first minimum constant in dimension $n$, with $H_n$ the $n$th harmonic
number. \cite[Section~5.6, p.~246]{GRSiegel} lists $\mathbb R\cap\Qb$ and the unions of towers of
number fields of bounded root discriminant among the known Siegel fields and asks whether fields such
as those of the totally real and of the totally $p$-adic numbers are Siegel fields. New are, under
the asymptotic minimal slope bound, the bounds of \cref{thm:adelic} for points of $\Ll^2$ and the
solutions of small height of \cref{thm:siegel} in $\Ll^3$, among the totally real numbers and among
the totally $p$-adic numbers.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0211} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0211}{\texttt{\rev}}, the commit at which
the batch was last changed. The file \path{batches/B0211/B0211/Statements/Main.lean} defines local
splitting data as \texttt{B0211.LocalSplittingData} and, in its namespace, $\Ll$, $\Oo$, $w_v$, $B$,
$\Lambda$, $\Psi$, $\kappa$ and the Galois condition as \texttt{field}, \texttt{integers},
\texttt{weight}, \texttt{integralBound}, \texttt{totalWeight}, \texttt{psi}, \texttt{kappa} and
\texttt{IsGalois}, the function $g_\theta$ as \texttt{B0211.quadraticMin}, the sets $\Tt_p$ and
$\Tt_p^{\mathrm{int}}$ as \texttt{B0211.totallyPAdic} and \texttt{B0211.totallyPAdicIntegers},
total reality as \texttt{B0211.totallyReal}, rank-two adelic spaces as
\texttt{B0211.RankTwoAdelicSpace} with $h_E$ and $\log H(E)$ as \texttt{heightE} and
\texttt{logDet}, the height $h_2$ as \texttt{B0211.logHeightEuclid}, the asymptotic minimal slope
bound as \texttt{B0211.AsymptoticMinimalSlopeBound}, and the statements of
\cref{thm:integral,thm:compare,thm:adelic,thm:siegel} as the propositions
\texttt{B0211.Statements.IntegralLowerBound}, \texttt{B0211.Statements.FieldComparison},
\texttt{B0211.Statements.SiegelBoundLocallySplit} and
\texttt{B0211.Statements.SiegelLemmaLocallySplit}. The height $h$ is \texttt{absLogHeight}$_1$ of
Mathlib. The file \path{batches/B0211/B0211/Verify.lean} proves the four propositions as the theorems
\texttt{B0211.R0574}, \texttt{B0211.R0575}, \texttt{B0211.R0576} and \texttt{B0211.R0577} and
prints their axioms. The batch is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}